\documentclass[10pt,a4paper,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\title[Optimal identification]{Optimal identification from individual resolvent readings with unknown normalization}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal identification from individual resolvent readings with unknown normalization}}
\begin{document}
\begin{abstract}
For a finite-order system a reading gives one vector $B^*(A+sI)^{-1}Bv$ at a new real shift. We determine the minimum deterministic worst-case number of readings for a self-adjoint system with $p$ inputs of unknown positive rank $r$ and unknown observable order $n$. It is $2n+p-r$ for $r\ge2$, and $2n+p$ for $r=1$. The shifts can be prescribed successively. One rule attains the bounds without knowing either rank and certifies uniqueness among all orders. For an arbitrary finite record we also characterize uniqueness among all orders by diagonal completion and a linear test on the bottom eigenspace. We force a dependence at a chosen square root of the shifts while keeping the same list independent for generic choices. A randomized version uses polynomially many real arithmetic operations and attains the same costs almost surely.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{1pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt}
\setlength{\textfloatsep}{11pt plus 2pt minus 2pt}
\setlength{\intextsep}{10pt plus 2pt minus 2pt}
\tableofcontents
\medskip
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Problem&Result&Section\\\midrule
Arbitrary finite record&Uniqueness test with boundary eigenvalues&\ref{rec}\\
Injective, $p\ge2$&$2n$ readings&\ref{finish}\\
Redundant inputs&Sharp costs at every rank&\ref{cost}\\
Computation&Polynomial arithmetic with randomization&\ref{random}\\\bottomrule
\end{tabular}
\end{center}
\section{The problem}
Let $A\ge aI$ be self-adjoint on a real Hilbert space, and let $B$ map $\mathbb R^p$ into it. At a new shift $s>-a$ we choose $v$ and receive
\[
 y=R(s)v,\qquad R(s)=B^*(A+sI)^{-1}B.
\]
We know $a$. Neither $M=B^*B$ nor any derivative is given. The observable space is the closed span of the solves $x=(A+sI)^{-1}Bv$. Its dimension is $n$. It contains the inputs by the limit of $sx$ and is invariant under the resolvents by divided differences and continuity. At finite dimension it is thus invariant under $A$. The competitors below may be infinite dimensional. Divided differences and limits give the inner products of all solves from $R$, so the order is intrinsic.

\begin{maintheorem}\label{main}
For distinct shifts revealed one at a time before the choice of input, the optimal deterministic worst-case cost at finite observable order for identification among all orders is
\[
 \begin{cases}
 2n+p-r & r=\operatorname{rank} B\ge2,\\
 2n+p & r=1,\\
 p & r=0 .
 \end{cases}
\]
One rule attains all costs with $n,r$ unknown. The positive-rank lower bounds hold even with known rank, adaptive shifts and finite spectra confined to a prescribed open band $(a,b)$.
\end{maintheorem}

Tangential Stieltjes interpolation and Loewner realization are treated in \cite{Bol,MA}. For known normalization of rank $r>0$ the cost is $2n-r+1$ \cite{Dir}. With unknown normalization the sharp bound uniform over ranks is $2n+p$ \cite{Un}. We develop the two lists of \cite{IX}, where the bounds differed by one reading above rank one. The last reading can already recover every missing derivative. The earlier counts serve as comparisons. We give the full argument for unknown normalization here. The main difficulty is making the required dependence compatible with all input relations. A second issue arises when several observed outputs lie on one line.

\section{When does a record determine the transform?}\label{rec}
Write $X,V,Y$ for the old solve, input and output columns, $S$ for the diagonal of shifts, $H=X^*X$ and $H_0$ for its off-diagonal part. We know
\[
 (H_0)_{ij}=(v_i^Ty_j-v_j^Ty_i)/(s_i-s_j)\quad(i\ne j),
 \qquad X^*AX=Y^TV-HS.
\]
For any diagonal completion $H$ of $H_0$ put $J=Y^TV-HS$. Write $E$ for the finite Gram space with column vectors $x_i$ having Gram matrix $H$.

\begin{theorem}\label{transcript}
The possible completions for systems with lower bound $a$ are precisely those satisfying
\[
 H\succeq0,\qquad\ker H\subseteq\ker Y,\qquad
 J=J^T,\quad J\succeq aH,\quad \ker H\subseteq\ker J .
\]
Each gives a realization on $E$ with $X^*A_0X=J$ and $B_0^*X=Y$. A consistent record determines $R$ among all orders if and only if the completion is unique and the only pair $(l,e)\in E\times\mathbb R^p$ satisfying
\[
 l^*X=e^TV,\qquad l\perp\ker(A_0-aI)
\]
is zero. If the pair condition fails, a realization on one extra dimension already changes the transform while preserving every reading.
\end{theorem}
\begin{proof}
The equations are necessary by compression to the solve span. Conversely the kernel conditions make the prescribed forms well defined there. Pairing against the spanning columns gives $(A_0+s_iI)x_i=B_0v_i$, so this compression realizes the record. The entire transform determines the diagonal by $H_{ii}=-v_i^TR'(s_i)v_i$. Two distinct feasible diagonals therefore produce different transforms.

Given one completion, any realization has this same compression after identifying the solve spans by their Gram matrices. Pair its off-diagonal block from $E$ and its exterior input component with an arbitrary vector of $E^\perp$. The resulting rows $l^*,e^T$ satisfy the displayed relation by the solve equations. Every bottom eigenvector in $E$ lies in $\ker(A-aI)$ since its quadratic form for $A-aI$ vanishes. Thus $l$ satisfies the orthogonality condition even for an unbounded competitor. If every pair is zero, $E$ reduces $A$ and contains the inputs.

Conversely, from a nonzero pair take $\lambda>a$ and
\[
 A'=\begin{pmatrix}A_0&\epsilon l\\\epsilon l^*&\lambda\end{pmatrix},
 \qquad B'=\binom{B_0}{\epsilon e^T}.
\]
For small positive $\epsilon$, the Schur complement on the orthogonal complement of the bottom eigenspace gives $A'\succeq aI$. Each old solve extends by zero. If the transforms agreed, the Schur formula would give $e^T=l^*(A_0+sI)^{-1}B_0$ for all $s>-a$. Taking $s\to\infty$ gives $e=0$, and evaluating at the recorded inputs then gives $l=0$. This contradiction proves the test.
\end{proof}

For instance, if the compression has no eigenvalue $a$, uniqueness after completion means precisely that $\binom XV$ has full row rank. The next argument forces this stronger conclusion at the optimal cost.

\section{Two column lists}
For now $B$ is injective. Let $Q$ be orthogonal projection off its range. For $-\min_i s_i<c<a$ put $t_i=\sqrt{s_i+c}$ and $T=\operatorname{diag}(t_i)$. We use
\[
 P=\binom{X}{XT},\qquad
 D=\begin{pmatrix}X\\V\\QXT\end{pmatrix}.
\]
Independence in this paper means independence for generic $c$ on this interval. Every test involves only algebraic functions. A nonzero one has only finitely many zeros there.

\begin{lemma}\label{union}
For $D$ the criterion for independence is, on every sublist $I$,
\[
 |I|\le \operatorname{rank}\binom{X_I}{V_I}+\operatorname{rank}QX_I.
\]
It implies independence of $P$.
\end{lemma}
\begin{proof}
In each column allow an arbitrary combination of its upper part and lower part, supported on disjoint rows. Independent choices exist precisely when the sums of the corresponding subspaces have the required dimensions. This is the vector form of Rado's theorem \cite{Rado}. Indeed split off any proper nonempty tight set by induction, then take the quotient by its span. With no such set, choose any nonzero representative for the first column and take the quotient by it. The strict inequalities preserve the criterion. This also proves the assertion for a single column.

By expansion of minors a successful choice gives a nonzero coefficient of a squarefree monomial when the lower parts have independent multipliers. Substitution of $t_i$ preserves nonvanishing. Products of distinct roots are independent over $\mathbb C(c)$, since continuation around $-s_i$ reverses just one sign. Finally, $BV_I\ker X_I\subset\operatorname{ran}X_I$ by $AX=BV-XS$. Injectivity gives
\[
 \dim V_I\ker X_I\le \dim(\operatorname{ran}B\cap\operatorname{ran}X_I).
\]
The rank sum is therefore at most twice $\operatorname{rank} X_I$, the criterion for $P$.
\end{proof}

We need a consequence at one prescribed new shift. Call a sublist tight when equality holds in the displayed criterion.
\begin{lemma}\label{tight}
Suppose $D$ is independent. If adding a new column destroys independence for every choice of input, the old list has length $2n$ and $\binom XV$ spans the observable space times $\mathbb R^p$.
\end{lemma}
\begin{proof}
By Lemma \ref{union}, for every input some tight sublist contains the new upper part in its upper span and the new lower part without multiplier in its lower span. Each such condition defines a subspace of inputs. A finite union of proper subspaces cannot cover, so one tight sublist works for all inputs.

Write $E$ for its solve span, $A_0,B_0$ for compression and projection there and $G_s=(A_0+sI)^{-1}$. All fresh solves lie in $E$, hence equal $G_sB_0v$. A relation $l^*X_I=e^TV_I$ with $l\in E$ therefore satisfies $l^*G_s B_0=e^T$. Testing on old columns gives $(s_i-s)l^*G_s x_i=0$, whence $l=e=0$. Thus $V_I\ker X_I=\mathbb R^p$, so $E$ contains the inputs and is invariant. It is the observable space. Tightness gives $|I|=(n+p)+(n-p)$, as required.
\end{proof}

\section{Avoiding dependence in the second list}
Put $L=TH_0-H_0T$. The kernel of $P$ is observable as $\ker L\cap\ker Y$. Indeed for $Yw=0$,
\[
 w^TTLw=-\langle Xw,(A-cI)Xw\rangle-\|XTw\|^2.
\]
Here and throughout choose $c$ below $a$ with all radicands positive, including the fresh one. The sign of $c$ in the quadratic form follows from $XS=BV-AX$. In particular the offset enters the radicand with a plus sign and the positive form with a minus sign. The converse follows from $L=TH-HT$. Suppose the old list is independent in $D$ and has length $k$. At the next shift $s$ put $t=\sqrt{s+c}$ and $C=T+tI$.

\begin{lemma}\label{border}
For either $Z=Y$ or $Z=YC$, the matrix $[L\ \ Z^T]$ has full row rank generically, also after restricting both data lists to any sublist. On
\[
 \mathcal{N}_Z=\{(d,u):Ld=Z^Tu\}
\]
each $d_j$ is a nonzero functional and $\dim \mathcal{N}_Z=p$.
\end{lemma}
\begin{proof}
For $Y$ use Lemma \ref{union} and the kernel test. On any sublist select $h=\dim\ker L$ rows of $Y$ giving independent functionals on the kernel. Border $L$ skew-symmetrically by these rows with zero bottom block. The bordered matrix is nonsingular by testing its first equation on the kernel. Its Pfaffian is a nonzero squarefree polynomial in the old roots, homogeneous of degree $(k-h)/2$ for sublist size $k$. After scaling the selected rows by $C$ on the right and their matching columns on the left, the terms of least degree in the old roots are precisely $t^h$ times the old Pfaffian. Every monomial is still squarefree in the old roots, since a Pfaffian pairs each index only once. Independence over $\mathbb C(c,t)$ proves the rank assertion. If $d_j$ vanished identically, row space would give $Lw=e_j$, $Zw=0$ up to sign. Skew symmetry gives $w_j=0$. Deleting $j$ contradicts the sublist result.
\end{proof}

\begin{lemma}\label{avoid}
Suppose $D$ is independent and the old list has length less than $2n$. From the observations one can specify finitely many proper real linear subspaces of inputs outside which the enlarged $D$ is independent. The same subspaces work simultaneously for every realization satisfying these hypotheses.
\end{lemma}
\begin{proof}
Put $C=T+tI$, $Z_0=-C^{-1}$ and $K=[Z_0,H]=C^{-1}LC^{-1}$. If the new column is generically dependent, write its coefficients as $b$ and put $w=(S-sI)b$. Then
\[
 Xb=x,\quad Vb=v,\quad Xw=0,\quad XC^{-1}w=Bu
\]
for some $u$, by the solve equations and the last block of $D$. In particular
\begin{equation}\label{M}
 Kw=Y^Tu,\qquad Yw=0,\qquad v=V(S-sI)^{-1}w .
\end{equation}
Without the middle equality the first equation has solution dimension $p$ in $(w,u)$, and no coordinate $w_i$ is identically zero, by Lemma \ref{border} with $w=Cd$.

If the image for $v$ is proper generically, avoid it at an ordinary specialization. Otherwise the middle equality is automatic and the map to $v$ is an isomorphism. Also $K$ is invertible, since $Kw=0$ implies $Yw=0$ and the bordered row rank is full. Thus
\[
 YK^{-1}Y^T=0 .
\]
Change the sign of one old root $t_j$. This preserves the identity as an identity of algebraic functions. It changes $K$ by a nonzero multiple of $e_j h_j^T-h_j e_j^T$ with $h_j=H_0 e_j$. Both matrices are invertible. Subtracting their inverse identities gives
\[
 (YK^{-1}e_j)(YK^{-1}h_j)^T
 -(YK^{-1}h_j)(YK^{-1}e_j)^T=0.
\]
Indeed the inverse update on these two columns has an invertible skew two by two middle matrix, by the matrix inversion lemma. Since the first vector is nonzero, on $w=K^{-1}Y^Tu$ the row $(H_0w)_j$ is a fixed multiple of $w_j$.

Specialize at a regular $c$, retaining the ranks above, and avoid each $w_j=0$ in input coordinates. A generic dependence now determines the entire old diagonal from $Hw=0$. All these candidate values are fixed before choosing $v$, by proportionality. The specialization is legitimate since \eqref{M} has a unique inverse there. In the proper-image case use a generic-rank basis and the vanishing of the augmented minors for membership.

Use the candidate $H$ to form the compression $E,A_0,B_0$ as in Lemma \ref{tight}. Discard impossible candidates. The tests are $H\ge0$, $\ker H\subset\ker Y$, and $J=Y^TV-HS$ symmetric, annihilating $\ker H$ and satisfying $J\ge aH$. These tests suffice for compression by taking the Gram space and the displayed pairings. If $\binom XV$ does not span $E\times\mathbb R^p$, take a nonzero relation $(l,e)$ and avoid the kernel of $e^T-l^*(A_0+sI)^{-1}B_0$, nonzero by the proof of Lemma \ref{tight}. A dependence would have the compressed solve and would preserve this relation. Otherwise the candidate is the whole observable system if correct. For an injective candidate with independent old $D$ and length below twice its order, avoid its generic dependence subspace, proper by Lemma \ref{tight}. This is a linear condition by expansion of minors in the last column.
\end{proof}

\section{The first possible dependence}
Before the stopping step we maintain, in addition to independence of $D$,
\begin{equation}\label{strict}
 |I|<2\operatorname{rank}X_I\qquad\text{on each nonempty sublist}.
\end{equation}
Equality on adjoining one column is possible only from a sublist of size $2m-1$ and solve rank $m$, with the new solve in its span. We must recognize the possible old Gram matrix without observing the norms.

\begin{lemma}\label{odd}
On a list of $2m-1$ columns satisfying \eqref{strict} with solve rank $m$ and output rank at least two, all entries of $H$ are determined under this rank hypothesis. At generic $c$ the space
\[
 \mathcal{D}=\{(d,u): Ld=-Y^Tu,\quad Yd=0\}
\]
has dimension $p-1$, has no identically zero $d_j$, and satisfies $Xd=0$, $XTd=B_0u$ for every member.
\end{lemma}
\begin{proof}
Work in the compression $E$ of dimension $m$. The image of $P$ is a hyperplane of $E\oplus E$. If $(l,z)$ is a nonzero normal, $B_0^*z\ne0$. Indeed $P$ augmented by $0\oplus\operatorname{ran} B_0$ spans by the same independent representative argument as Lemma \ref{union}. More precisely, after deleting \emph{any} one column of $P$, two free columns in $0\oplus\operatorname{ran}B_0$ complete the remaining columns to a basis. For the criterion let $F$ be the solve span of any remaining sublist $I$. We need
\[
 |I|+2\le 2\dim F+\dim((F+\operatorname{ran}B_0)/F).
\]
For the empty set use the output rank. Otherwise the only possible failure is $|I|=2\dim F-1$ and $\operatorname{ran}B_0\subset F$. In this case $F$ is invariant for $A_0$ by the compressed solve equations and contains all compressed solves, impossible since $|I|\le2m-2$. The cases with fewer free columns follow as well. Multilinearity and independent root signs justify the generic assertion.

Thus the pairs with $Pd=(0,B_0u)$ form a space of dimension $p-1$. No $d_j$ vanishes identically by the two-column completion. These pairs belong to $\mathcal D$. Projection of $\mathcal D$ to $u$ is injective by the kernel test. Equality of its dimension with $p$ would give $\ker L\subset\ker Y$ by applying all right hand sides, contrary to odd size and independence of $P$. Thus these are all the pairs. Using a member with all coordinates nonzero gives $H_{jj}=-(H_0d)_j/d_j$.
\end{proof}

In applying the lemma there is no need to know whether the rank hypothesis holds. Compute the candidate if the observable tests pass, and otherwise there is no such realization.

\section{Collinear outputs}\label{line}
Suppose $p\ge2$ and that the first $p$ outputs are independent. On a sublist $I$ of size $2m-1$ and possible rank $m$, normalize collinear outputs to the same nonzero $y$ by scaling the corresponding inputs and solves. In the compression to their solve span $E$ write $B_0=b y^T$, $f_i=y^Tv_i>0$. Then
\[
 x_i=f_i(A_0+s_iI)^{-1}b,\qquad
 b^T(A_0+s_iI)^{-1}b=1/f_i .
\]
The scalar resolvent has $m$ distinct poles, with positive residues, since the solves span $E$.

If $H_{ji}$ varies with $i\in I$ for any outside column $j$, there is at most one possible scalar resolvent. Indeed the functions
\[
 f(s)=b^T(A_0+sI)^{-1}b,\qquad
 g(s)=x_j^*(A_0+sI)^{-1}b
\]
have common monic denominator of degree $m$ and numerators of degree less than $m$, with prescribed values $1/f_i,H_{ji}/f_i$ respectively. In the second formula project $x_j$ onto $E$. For two such pairs the cross differences of the numerators times the opposite denominators are multiples of $\prod_{i\in I}(s-s_i)$. If the first difference is nonzero, the denominators must be coprime since neither vanishes at a node. Subtracting a constant multiple of the first function from the second gives identical proper functions for the two candidates, necessarily zero. This contradicts variation. If the first difference vanishes the minimal denominator is unique. This argument also gives a linear computation by clearing the node equations. A second solution of the linear equations, even without positivity, could be mixed by a sufficiently small amount with the valid one to preserve nonvanishing at the nodes and coprimality of the first numerator and denominator. The recovered derivatives give $H_{ii}=-f_i^2 f'(s_i)$.

There remains the case $H_{ji}=h_j$ for each outside $j$ and all $i\in I$. The projection of $x_j$ on $E$ equals $h_j b$ by pairing with every $x_i$. Thus a new solve in $E$ with output $\gamma y$ must satisfy
\begin{equation}\label{lineeq}
 y_j^Tv=\gamma\big(v_j^Ty+(s-s_j)h_j\big)\qquad (j\notin I).
\end{equation}
The outside outputs span at least $p-1$ dimensions. For $p\ge3$, or if they span all inputs, the possible $v$ therefore lie in a proper subspace.

For $p=2$ use the first two outputs $y_1,y_2$ as representatives of their lines. Define the affine scalar $c_*(s)$ by $c_*(s_1)=v_1^Ty_2$, $c_*(s_2)=v_2^Ty_1$. At the third reading choose $v_3$ with both pairings nonzero and
\begin{equation}\label{sign}
 c_*(s_3)(y_1^Tv_3)(y_2^Tv_3)<0
 \quad\text{if }c_*(s_3)\ne0 .
\end{equation}
These open choices allow any finite number of subspace avoidances.

\begin{lemma}
With this choice the remaining case of \eqref{lineeq} for $p=2$ and outside span one cannot give a new equality in \eqref{strict}.
\end{lemma}
\begin{proof}
The two output groups are the two lines through the first outputs. Normalize the two groups to $y_1,y_2$. If equality occurs, $B$ maps some input to $b$. Indeed on the enlarged group of $2m$ solves in $E$, if $V\ker X=0$ then $y^TV=l^*X$ for some $l$. The proper rational function $l^*(A_0+sI)^{-1}b$ would equal one at $2m$ nodes, impossible. Thus $BV\ker X$ is nonzero by injectivity and is contained in $E$ by the solve equations. Its range lies in the line of $b$ by projection to $E$.

For $Bu=b$ we now have $h_j\|b\|^2=u^Ty_j$ on the outside group, so all normalized cross entries are equal. Consequently the normalized input of every old reading on either line has pairing with the other representative equal to $c_*(s_i)$, by the divided differences. This also holds for the added reading by \eqref{lineeq}. In particular it holds at the third. Its pairing with its own representative is positive after normalization, contrary to \eqref{sign} or to nonzero pairings in the zero case.
\end{proof}

\section{Compression to each sublist}\label{compression}
In fact we preserve the stronger inequalities
\begin{equation}\label{strong}
 |I|\le 2m_I+\beta_I-r_I,\quad
 m_I=\operatorname{rank}X_I,\quad
 \beta_I=\dim V_I\ker X_I,\quad r_I=\operatorname{rank}Y_I.
\end{equation}
Since $B^*$ is injective on $\operatorname{ran}B$, the dimension of $\operatorname{ran}B\cap\operatorname{ran}X_I$ is at most $r_I$. Thus \eqref{strong} implies independence of $D$. Initially $m_I=r_I=|I|$.

\begin{lemma}\label{compress}
If \eqref{strict} and \eqref{strong} hold, finitely many proper subspace avoidances computed from the data ensure \eqref{strong} after one more reading, even if \eqref{strict} becomes equality.
\end{lemma}
\begin{proof}
If the solve rank increases, the right side goes up by at least one. Otherwise the new solve lies in the old sublist span $E$, the output rank stays fixed and failure requires old equality and no increase of $\beta_I$. In this case the augmented column $\binom{x}{v}$ lies in the old augmented span.

Compress the system to $E$ and restrict inputs to $W=\operatorname{ran}Y_I$, projecting the old $v_i$ onto $W$. This keeps all old solves and outputs on $I$ since $\ker B_0=W^\perp$. The compressed input on $W$ is injective, and the observable order is $m_I$. On each $J\subset I$ projection preserves $\beta_J$. Indeed if $u\in V_J\ker X_J$ then $Bu\in E$ and hence $B_0u=Bu$. Projection can kill such a $u$ only if it is zero. Output ranks also stay the same. Thus \eqref{strong} implies independence of the compressed $D$ on $I$, whose length is less than $2m_I$.

Apply Lemma \ref{avoid} on these projected data and pull back the excluded subspaces. If failure occurred, the fresh solve in $E$ would be the compressed solve. Neither the augmented rank nor the projected solve span would grow. The sum of ranks in Lemma \ref{union} would still be
$(m_I+\beta_I)+(m_I-r_I)=|I|$ on the enlarged list, a contradiction. For the empty sublist simply exclude zero.
\end{proof}

\section{Using the last reading}\label{finish}
First take injective inputs with $p\ge2$. Choose the first $p$ directions successively perpendicular to the earlier outputs. Since $v^Ty>0$, the outputs are independent. This gives both invariants. At subsequent readings impose Lemma \ref{compress}, the third-reading rule when applicable, and the following requirements on every odd sublist $I$ of size $2m-1$.

For collinear outputs use Section \ref{line}. It either avoids a proper subspace, rules out equality or gives a Gram candidate. For other sublists use Lemma \ref{odd}. Discard invalid candidates and those failing rank $m$ or \eqref{strict} on the old sublist. With a candidate form its compression. If $\binom{X_I}{V_I}$ fails to span $E\times\mathbb R^p$, a new solve in $E$ need not preserve an old relation. We therefore use the \emph{whole old record} to test membership, as follows.

Given $H_I$ we know $X_I^*x_j$ for every outside $j$, hence its projection $z_j$ onto $E$. Let $x_0=(A_0+sI)^{-1}B_0v$. If the fresh solve lies in $E$, necessarily
\begin{equation}\label{outside}
 v^Ty_j-v_j^TB_0^*x_0=(s-s_j)z_j^*x_0\qquad(j\notin I).
\end{equation}
For a proper sublist even one outside index gives a proper subspace to avoid whenever the candidate is correct. Indeed set
\[
 l=(A_0+s_jI)z_j-B_0v_j,\qquad e=B_0^*z_j-y_j .
\]
Divided differences give $l^*X_I=e^TV_I$. Equation \eqref{outside} is $l^*x_0=e^Tv$. If this holds for every input, the argument of Lemma \ref{tight} gives $l=e=0$. Thus $z_j$ is the compressed solve and its output equals $y_j$. The squared $(A+s_j I)$-norm of $x_j-z_j$ is $v_j^T(y_j-B_0^*z_j)=0$. Now $I$ together with $j$ violates \eqref{strict}. Discard such a candidate.

Suppose the candidate concerns the whole old list of size $k=2m-1$. Then $Y$ has rank $p$ and $B_0$ is injective. For generic $c$ the directions giving a dependence in the enlarged $P$ of this candidate at this particular $c$ form the hyperplane
\begin{equation}\label{target}
 \mathcal{H}_c=\{V(T-tI)^{-1}d-u:(d,u)\in\mathcal{D}\}.
\end{equation}
Indeed put $b=(T-tI)^{-1}d$. From $Xd=0$ and $XTd=B_0u$ we get
\[
 XTb=tXb,\qquad (A_0+sI)Xb=B_0(Vb-u).
\]
Conversely a dependence expressing the fresh doubled solve using $b$ gives these same equations and hence the pair $(d,u)$ with $u=Vb-v$. The map in \eqref{target} is injective by independence of the old $P$ at this specialization.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.88]
\draw[->] (-2,0)--(2.4,0);
\draw[->] (0,-1.35)--(0,1.65);
\foreach \x in {.4,.9,1.5} {\draw[gray] (-1.8,-\x)--(1.8,\x);}
\draw[very thick,Teal] (-1.9,1.12)--(1.9,-1.12) node[right] {$\mathcal H_c$};
\fill (1.36,-.802) circle (2pt) node[below] {$v$};
\draw[->] (3.3,0)--(4.6,0);
\node at (7,.7) {$Xb=x,\quad XTb=tx$};
\node at (7,0) {$d=(T-tI)b$};
\node at (7,-.7) {$Hd=0$};
\node[Blue] at (7,-1.6) {$H_{ii}=-(H_0d)_i/d_i$};
\node[Blue] at (0,-2.1) {input plane, $p=2$};
\end{tikzpicture}
\caption{The forbidden subspaces are fixed before the choice of $c$. The last direction puts the doubled solve in the old span for one $c$ and reveals a relation among the old solves.}
\end{figure}

The hyperplanes vary. In fact no fixed nonzero $v$ belongs for generic $c$. The new compressed solve is nonzero, so \eqref{strict} on the old list gives the non-strict criterion of Lemma \ref{union} for two copies of the solves after adding it. Thus the enlarged $P$ is generically independent. Since $p\ge2$, choose $c$ so the hyperplane is contained in none of the finitely many forbidden subspaces. Choose a direction on it avoiding those subspaces and with all $d_i\ne0$, possible by Lemma \ref{odd}. The sign requirement is at old length two only. When there is no whole-list candidate choose freely subject to the avoidances.

\subsection*{Stopping}
After this targeted reading look for a dependence in the enlarged $P$ at the chosen $c$ by the observable kernel test. Require independence on the old list at that $c$ and normalize the last coefficient to $-1$. Require that $d=(T-tI)b$ have no zero coordinate. The relation $Xd=0$ gives the entire old $H$. The new solve is $Xb$, so the enlarged Gram matrix is known too. Stop if the enlarged augmented span is the whole product of its solve space with the inputs. Indeed every realization has the same Gram matrix and hence the same compression. Full augmented span forces the inputs into the solve space by the solve equations, and then forces invariance. This proves uniqueness among all orders.

If any equality in \eqref{strict} occurs, the only possibility left is the whole old list with its correct candidate and fresh solve in its span. The dependence test must succeed since the compressed solve is the true solve. By \eqref{strong} on the enlarged list, $2m\le2m+\beta-p$, so the augmented span is full. Thus we stop. Otherwise both invariants persist. Length $2n$ forces equality at the latest. All deterministic choices above are finite algebraic computations. Generic ranks and subspace containments can be tested by expansion in products of distinct roots and clearing rational denominators. Specializations and choices outside finitely many subspaces can also be found by enumeration in dense coordinates.

\section{Unknown rank and optimality}\label{cost}
During the first $p$ readings choose a nonzero vector perpendicular to preceding independent outputs and preceding zero-response inputs. A zero response identifies an input in $\ker B$ by positivity. A nonzero response adds an independent output perpendicular to all identified kernel inputs. Thus after $p$ readings we know the active space and can project the nonzero readings onto it. They provide the initial independent outputs. Use orthonormal coordinates on the active space, or take a basis matrix $F$ and use outputs $F^Ty$ and inputs $(F^TF)^{-1}F^Tv$ for the input operator $BF$. The $p-r$ zero readings cost the difference in the bound. At rank zero fewer than $p$ zero replies leave a possible hidden nonzero input.

At rank one divide by the active input coordinate to obtain scalar values. At each odd length $2j+1$ divide the unknown spectral measure by $\prod_i(x+s_i)$. Partial fractions give every moment through $2j$. At the first singular moment matrix on powers through $j$, a nonzero polynomial of degree at most $j$ vanishes on the support of every competitor, by integrating its square. Vandermonde inversion on the real roots in the allowed range gives the divided weights. Singularity occurs at $j=n$ for an $n$-point spectrum. This takes $2n+1$ active readings.
\subsection*{Lower bounds}
First hide $p-r$ directions by zero replies, fixing an active $r$-space perpendicular to them. In its coordinates answer the next $2r-1$ readings using $A_0=\lambda I_r$, $B_0=I_r$, $a<\lambda<b$. There is a nonzero pair $(l,e)$ with $l^Tx_i=e^Tv_i$ on these readings. Put $d=n-r$. For $d>0$ couple an auxiliary system with diagonal operator $C$ and one column $w$ by
\[
 A=\begin{pmatrix}A_0&lw^T\\wl^T&C\end{pmatrix},
 \qquad B=\binom{I_r}{we^T}.
\]
Old solves extend by zero. At fresh shifts the correction to the base response is
\[
 (e-l/(\lambda+s))(e-l/(\lambda+s))^T
 \frac{z(s)}{1-\|l\|^2 z(s)/(\lambda+s)},\qquad
 z(s)=w^T(C+sI)^{-1}w .
\]
Take $d$ distinct diagonal entries in the band different from $\lambda$, avoiding $l=(\lambda-C_{ii})e$, and all entries of $w$ small and nonzero. The observable order is $n$. Indeed an eigenvector $(x,y)$ perpendicular to the inputs has $x=-e w^Ty$. If $w^Ty=0$ then $Cy$ is proportional to $y$, impossible for a nonzero such vector. Otherwise its eigenvalue $\mu$ satisfies $l=(\lambda-\mu)e$. If $e=0$ this is impossible. For $e\ne0$ the only possible $\mu$ is separated from the spectrum of $C$, whereas $(C-\mu I)y=w(l^Te)w^Ty$ is then impossible for small $w$.

Any $2d$ further readings leave another scalar transform possible. Divide the $d$-atom measure by the product of the $2d$ linear factors $x+s_i$ at these shifts, padding if needed. On the divided measure let $T$ multiply by $x$, $u=1$, and couple $T$ to a new interior eigenvalue by a small column perpendicular to $u,\ldots,T^{d-2}u$ but not to $T^{d-1}u$. Such a column exists by Vandermonde independence. Extend $u$ by zero. The first $d-1$ powers are unchanged and power $d$ changes only in the last coordinate. Pairing powers shows that moments through $2d-1$ agree and the moment at $2d$ changes. Restoring the product preserves all specified values and changes the total mass. The new coupling can be arbitrarily small, so the extended system remains in the band. The response formula distinguishes the transforms. For $d=0$ the base itself admits a one-dimensional extension after $2r-1$ readings by the same pair construction. This proves the lower bound. At rank one apply the scalar construction directly after the $p-1$ zero replies with $d=n$. All alternatives preserve the adaptive transcript.

\section{Random directions and a verifiable certificate}\label{random}
There is no need to enumerate sublists in a randomized implementation. At even old length draw from a density on input space, observing the open sign rule when required. At odd length compute $\mathcal D$ and the map in \eqref{target} at two independent offsets with densities in the admissible interval. Require dimension $p-1$, injectivity, no identically zero coordinate $d_i$ and two distinct image hyperplanes. If all tests pass, draw on the first hyperplane from a density in its basis. Otherwise draw in the full space. Use the stopping test at the first offset in the targeted case.

Condition on the past and the fresh shift. For a correct whole-list candidate all tests pass almost surely, and the selected pair has every $d_i\ne0$ almost surely. Even without such a candidate, a generically constant hyperplane fails the two-image test almost surely. A varying algebraic hyperplane is contained in each fixed proper subspace only at finitely many regular offsets, by the minors for containment. Thus all the avoidances still hold almost surely. The induction proves the asserted costs for each fixed system. This uses polynomially many real arithmetic operations per step, including square roots and continuous draws. For instance at the sign step one may sample the two pairings directly. Finite precision and finite random grids do not have this probability-one guarantee.

For rational arithmetic one can instead use shifts $s_i=t_i^2-c$ with distinct prescribed positive rational $t_i$ at a common rational $c<a$. The kernel and stopping tests remain valid at that individual offset, even with arbitrary signs on the roots. If the tests succeed they certify the system. A single offset need not permit the optimal choices.
\newpage
\subsection*{Question}
Can a deterministic algorithm attain the sharp costs with polynomial arithmetic work per reading?
\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}